\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{thmA}{Theorem}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}\newtheorem{remark}[theorem]{Remark}\newtheorem{question}[theorem]{Question}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\bd}{\partial}\newcommand{\cb}{\bar c}\newcommand{\SxS}{S^1\!\times S^2}
\title{Fibered slice disks and forks of ribbon concordances}
\author{Maksym Yaromych}
\address{Yaromych Discovery Lab}
\urladdr{https://orcid.org/0009-0005-3299-6695}
\date{30 December 2026}
\begin{document}
\begin{abstract}
We prove three statements about the gap between slice and ribbon knots. (A) Let $K\subset S^3$ be a fibered knot which bounds a slice disk in a homology ball such that the fibration of $K$ extends to the exterior of the disk. Then $K$ is homotopy-ribbon. If the fiber of the disk exterior is a handlebody this is due to Casson and Gordon; here the fiber is arbitrary. (B) Two fibered knots which are minimal for handle-ribbon concordance and have a common fibered upper bound are equal. This follows from (A) and a theorem of Agol and Ren. (C) Suppose that two knots $K$ and $K'$ both lie below a knot $J$ in the sense of ribbon concordance, and that the two systems of surgery curves which describe these concordances are disentangled in a sense made precise below. Then $K$ and $K'$ both lie above a common third knot, for handle-ribbon concordance in homotopy $S^3\times I$'s. So a fibered counterexample to the homotopy-ribbon version of the slice--ribbon conjecture bounds only disks with non-fibered exterior, and two different minimal knots in one concordance class are joined only by entangled pairs of concordances. These results do not decide the slice--ribbon conjecture.
\end{abstract}
\maketitle

\section{Introduction}
A knot $K$ in $S^3=\bd B^4$ is \emph{slice} if it bounds a smooth disk in $B^4$, and \emph{ribbon} if the disk can be chosen such that the distance from the centre of $B^4$ has no local maxima on it. Fox asked whether every slice knot is ribbon \cite[Problem 25]{Fo}. A positive answer is known as the slice--ribbon conjecture. There is a notion in between. A knot $K$ is \emph{homotopy-ribbon} if it bounds a disk $D$ in a homotopy $4$--ball such that $\pi_1(S^3\smallsetminus K)\to\pi_1$ of the disk exterior is onto. Ribbon knots are homotopy-ribbon, and it is not known whether slice knots are.

For fibered knots this can be expressed by the monodromy. Let $K$ be fibered. Capping off the fiber we obtain a closed surface $F$ and the \emph{closed monodromy} $\varphi\colon F\to F$; its mapping torus is the $0$--surgery on $K$. Casson and Gordon proved that $K$ is homotopy-ribbon if and only if $\varphi$ extends over a handlebody \cite[Theorem 5.1]{CG}. Our first result says that it is enough if $\varphi$ extends over any $3$--manifold for which the mapping torus has the integral homology of a circle.

\begin{thmA}\label{thm:A}
Let $K\subset S^3$ be a fibered knot. Suppose that $K$ bounds a slice disk $D$ in a homology ball with boundary $S^3$, and that the fibration over $S^1$ of the $0$--surgery on $K$ extends to a fibration of the exterior of $D$. Then the closed monodromy of $K$ extends over a handlebody. So $K$ is homotopy-ribbon.
\end{thmA}
Conversely, a homotopy-ribbon fibered knot bounds a disk with fibered exterior in a homotopy ball, with a handlebody as fiber, by \cite{CG}. So for fibered knots the homotopy-ribbon version of the slice--ribbon conjecture is equivalent to a positive answer to the following question.
\begin{question}\label{q:fib}
Does every fibered slice knot bound a slice disk with fibered exterior in some homology ball, such that the fibration extends the one on the boundary?
\end{question}

\subsection*{Related work on fibered disks} Larson and Meier \cite[Theorem 1.1]{LM} proved that a slice disk in $B^4$ with fibered exterior is homotopy-ribbon if and only if its fiber is a handlebody. So if the fiber in Theorem~\ref{thm:A} is not a handlebody, then $D$ is not a homotopy-ribbon disk, but the theorem says that $K$ bounds another disk, in a possibly different homotopy ball, which is. Casson and Gordon's work leads to the question whether every homotopy-ribbon disk of a fibered knot has a fibered exterior; M.~Miller \cite{Mil} proved this for ribbon disks under a transversality condition, in particular for ribbon disks with two minima. Question~\ref{q:fib} is different, since we may choose the disk but only know that the knot is slice.

Theorem~\ref{thm:A} belongs to the subject of Bonahon's paper \cite{Bo} on cobordism of surface automorphisms. In \cite[Section 9]{Bo} he compares null-cobordant automorphisms with those that bound an automorphism of a handlebody. A null-cobordant orientation-preserving periodic automorphism of a connected surface extends over a handlebody \cite[Proposition 9.1]{Bo}, and every null-cobordant automorphism does so after a stabilization of bounded order \cite[Theorem 9.4]{Bo}. Theorem~\ref{thm:A} says that no stabilization is needed if the mapping torus of the null-cobordism has the integral homology of a circle. The rational homology of a circle is not enough (Remark~\ref{rem:hyp}). Whether an automorphism extends over a handlebody can be decided algorithmically by work of Casson and Long \cite{CL}; see also \cite[Corollary 1.11]{AR}.

\subsection*{Minimal fibered knots} We write $K\le_hJ$ if there is a handle-ribbon concordance from $K$ up to $J$ in some homotopy $S^3\times I$; see Section~\ref{sec:forks}. Theorem~\ref{thm:A} and a theorem in the recent preprint \cite[Theorem 1.13]{AR} have the following consequence.
\begin{thmA}\label{thm:M}
Let $K_1,K_2$ be fibered knots which are both minimal for $\le_h$. If there is a fibered knot $J$ with $K_1\le_hJ$ and $K_2\le_hJ$, then $K_1=K_2$ as oriented knots.
\end{thmA}
For hyperbolic knots of genus at most $3$ this is stated without proof by Agol and Ren \cite[after Question 1.15]{AR}. They ask whether any two concordant fibered knots have a common fibered upper bound, and they note that it is open whether every concordance class has a unique minimal element.

\subsection*{Forks} The third result concerns ribbon concordance. This relation was introduced by Gordon \cite{Go}, and Agol \cite{Ag} proved that it is a partial order. We write $K\le J$ if $K$ lies below $J$, that is, if there is a concordance from $K$ to $J$ without local maxima; so $K$ is ribbon if and only if the unknot lies below $K$. If $K$ is slice, there is a knot $J$ such that $K$ and the unknot both lie below $J$. So the slice--ribbon conjecture is a special case of the question whether every concordance class has a unique minimal element; see \cite{Go,Lo} and \cite[after Corollary 1.14]{AR}. We call a pair of ribbon concordances with the same upper end a \emph{fork}, and describe it by two framed links $\beta,\beta'$ in the exterior of $J$. Definitions are given in Section~\ref{sec:forks}. The arrow $J\xrightarrow{\beta}K$ means that surgery on $\beta$ leads from the exterior of $J$ to that of $K$, up to summands $\SxS$.
\begin{thmA}\label{thm:B}
Let $J\xrightarrow{\beta}K$, $J\xrightarrow{\beta'}K'$ be a disentangled fork. Then there is a knot $L\subset S^3$ with $K\xrightarrow{\beta'}L$ and $K'\xrightarrow{\beta}L$.
\end{thmA}
The corresponding concordances lie in homotopy $S^3\times I$'s. If every fork could be closed up in this way, every slice knot would be handle-ribbon in a homotopy ball (Proposition~\ref{prop:fox}). We do not know whether this is true for entangled forks.

\subsection*{Outline} Sections 2 to 6 prove Theorem~\ref{thm:A} by induction on the genus, and at the end of Section 6 we deduce Theorem~\ref{thm:M}. We first make the fiber $N$ of the disk exterior irreducible, with incompressible boundary, and atoroidal. Then $N$ splits into interval bundles over surfaces and into pieces on which the monodromy is periodic. The homology condition forces the pattern of this splitting to be a tree, and it gives enough arithmetic information about the periodic pieces to replace each of them by a handlebody such that the whole becomes a handlebody. Section 7 contains the proof of Theorem~\ref{thm:B}, which does not depend on the earlier sections. Section 8 describes what was checked by computer and what was not.

\section{Fillings}
\begin{definition}
Let $\varphi$ be an orientation preserving homeomorphism of a closed connected oriented surface $F$, with mapping torus $M$. A \emph{filling} of $(F,\varphi)$ is a compact connected oriented $3$--manifold $N$ with $\bd N=F$, together with a homeomorphism $\Phi$ of $N$ which extends $\varphi$ up to isotopy, such that the projections to $S^1$ induce isomorphisms $\tau\colon H_1(M;\Z)\cong H_1(W;\Z)\cong\Z$, where $W\supset M$ is the mapping torus of $\Phi$.
\end{definition}
In Theorem~\ref{thm:A} let $M$ be the $0$--surgery on $K$ and $W$ the exterior of $D$. The fiber of $W$ is connected, because $\tau$ is primitive, and it is a filling of the closed monodromy. So Theorem~\ref{thm:A} follows from
\begin{theorem}\label{thm:fill}
If $(F,\varphi)$ has a filling, then $\varphi$ extends over a handlebody.
\end{theorem}
The proof is by induction on the genus of $F$ and takes Sections 2--6. For $F=S^2$ there is nothing to show. We write $k$ for a field. By the Wang sequence, for a filling and for every $k$ the maps $\varphi_*-1$ on $H_1(F;k)$ and $\Phi_*-1$ on $H_1(N;k)$ are invertible. Conversely, if $\Phi_*-1$ is invertible on $H_1(N;k)$ for all $k$, then $H_1(W;\Z)=\Z$. As $M$ is connected and $H^1(W;k)\to H^1(M;k)$ is injective,
\begin{equation}\label{h3} H_3(W;k)\cong H^1(W,M;k)=0.\end{equation}

\subsection*{Irreducible fillings}
\begin{lemma}\label{lem:prime}
Let $N$ be a compact connected orientable $3$--manifold whose boundary is connected and not a sphere, $N_0$ its prime summand containing $\bd N$, and $\Phi$ a homeomorphism of $N$ fixing a base point on $\bd N$. Then $\Phi_*$ maps the free factor $\pi_1(N_0)$ of $\pi_1(N)$ to itself, and $\Phi|_{\bd N}$ extends to a homeomorphism of $N_0$ which induces this automorphism.
\end{lemma}
\begin{proof}
The manifold $N_0$ is irreducible. Consider compact connected $P\subset N$ containing $\bd N$ whose other boundary components are spheres, and let $\widehat P$ be $P$ with these spheres capped by balls. Let $P_1$ be $N_0$ minus a ball, $P_2=\Phi(P_1)$ and $\Sigma=\Phi(\bd P_1\smallsetminus\bd N)$. Then $\widehat P_1\cong\widehat P_2\cong N_0$. Starting with $P=P_1$ we change $P$, keeping the subgroup $\pi_1(P)$ and the manifold $\widehat P$ rel $\bd N$, until $\Sigma\cap\bd P=\emptyset$. Let $E\subset\Sigma$ be an innermost disc, with $\bd E$ on a sphere $R\subset\bd P$. If $E$ lies outside $P$, replace $P$ by $P\cup \nu(E)$. If $E\subset P$, then $E$ together with one of the two discs of $R$ bounds in the irreducible manifold $\widehat P$ a ball away from $\bd N$ and from the ball that caps $R$; replace $P$ by the component of $P\smallsetminus \nu(E)$ containing $\bd N$, which removes a punctured ball. Both changes have the stated properties and reduce $\Sigma\cap\bd P$.

Now let $P'$ be the component of $P\cap P_2$ containing $\bd N$. Both $P$ and $P_2$ are obtained from $P'$ by attaching pieces along spheres. These spheres bound balls in $\widehat P$, respectively in $\widehat P_2$, on the side away from $\bd N$. So all pieces are punctured balls, $\pi_1(P)=\pi_1(P')=\pi_1(P_2)$ as subgroups of $\pi_1(N)$, and $\widehat P\cong\widehat{P'}\cong\widehat P_2$ rel $\bd N$. Compose $\Phi\colon\widehat P_1\to\widehat P_2$ with this identification.
\end{proof}
A version of this lemma without control of the fundamental group is in \cite[Appendix A]{Bo}. If $N$ is a filling, then $H_1(N_0;k)$ is an invariant subspace of $H_1(N;k)$, so the monodromy minus $1$ is invertible on it, and $N_0$ is again a filling. Hence $(F,\varphi)$ has an irreducible filling.

\subsection*{Compressible fillings}
Let $N$ be an irreducible filling with compressible boundary, and $C$ the characteristic compression body of $\bd N$ in $N$. It is unique up to isotopy \cite[Theorem 2.1]{Bo}, so we may assume $\Phi(C)=C$. Put $N'=\overline{N\smallsetminus C}$. The components of $\bd N'$ have positive genus, smaller than that of $F$. If $N'=\emptyset$, then $N$ is a handlebody.

Otherwise write $W=W_C\cup W_{N'}$. As $C$ is $\bd N'\times I$ with $1$--handles attached, $H_1(\bd N';k)\to H_1(C;k)$ is injective with invariant image, and $H_1(C;k)$ is a quotient of $H_1(F;k)$. So the monodromy minus $1$ is invertible on $H_1(\bd N';k)$. By Mayer--Vietoris $H_1(N';k)\to H_1(N;k)$ is injective, so the same is true for $H_1(N';k)$. Moreover $H_3(\bd W_{N'};k)\to H_3(W_C;k)$ is an isomorphism, and by \eqref{h3} the map $H_3(\bd W_{N'};k)\to H_3(W_C;k)\oplus H_3(W_{N'};k)$ is onto. So $H_3(W_{N'};k)=0$. For a component $W'$ of $W_{N'}$ we get $H^1(W',\bd W';k)=0$, hence $\bd W'$ is connected and $H^1(W';k)\to H^1(\bd W';k)$ is injective for all $k$. So $H_1(\bd W';\Z)\to H_1(W';\Z)$ is an isomorphism of infinite cyclic groups. In particular the components of $N'$ have connected boundary, and with the first return maps they are fillings. By induction the return maps on $\bd N'$ extend over handlebodies, and so $\varphi$ extends over the union of $C$ with handlebodies, which is a handlebody.

\medskip\noindent
\emph{From now on we assume that all irreducible fillings of $(F,\varphi)$ have incompressible boundary.} The genus of $F$ is at least $2$: for a torus, the kernel of $H_1(F;\F_2)\to H_1(N;\F_2)$ is an invariant line, on which $\varphi_*-1$ vanishes.

\section{Atoroidal fillings}
\begin{lemma}\label{finite}
Let $X$ be compact, orientable and irreducible, with $\bd X$ one incompressible torus. Every homeomorphism of $X$ acts on $H_1(\bd X)$ with finite order.
\end{lemma}
\begin{proof}
Pass to a power that preserves the pieces of the JSJ decomposition, their boundary components and the orientations of the Seifert fibers, and is isotopic to the identity on the hyperbolic pieces. On a torus between two Seifert pieces it preserves two different fiber slopes, so, after passing to a power again, it acts trivially there, as on tori adjacent to hyperbolic pieces. If $\bd X$ lies in a hyperbolic piece we are done. Otherwise it lies in a Seifert piece $S$ on which the map may be assumed to be fiber preserving. On each boundary torus it is $\delta\mapsto\delta+nh$, $h\mapsto h$, where $h$ is the fiber and $\delta$ a cross curve. The sum of the numbers $n$ over all boundary tori of $S$ is $0$, because two sections over the base minus the cone points differ by a class whose total boundary degree is zero, and the meridians of exceptional fibers are preserved. As $n=0$ on all other tori, $n=0$ on $\bd X$.
\end{proof}

\begin{lemma}\label{ator}
$(F,\varphi)$ has an irreducible atoroidal filling.
\end{lemma}
\begin{proof}
\emph{Step 1: replacing one side of the tori.} Let $N$ be an irreducible filling which contains essential tori, and $N_1$ the component containing $F$ of the complement of the JSJ tori. As the genus of $F$ is at least $2$, $N_1$ is atoroidal. No JSJ torus $T$ has $N_1$ on both sides: otherwise a loop in $N_1\cup T$ crosses $T$ once and no other torus, so the mapping torus of the orbit of $T$ is dual to a class in $H^1(W;\F_2)=\F_2\tau$ which is not $0$ on a loop in $N$, while $\tau$ vanishes on $N$.

Let $X$ be the union of the components of $\overline{N\smallsetminus N_1}$ in one $\Phi$--orbit, with mapping torus $W_X$, and let $W_1$ be the mapping torus of $N_1$. The classes of the components of $\bd W_1\smallsetminus M$ are independent in $H_3(W_1;k)$. So, by \eqref{h3} and Mayer--Vietoris, $H_3(W_X;k)=0$ for every orbit. As before, $\bd W_X$ is connected and
\begin{equation}\label{onto} H_1(\bd W_X;\Z)\to H_1(W_X;\Z)\ \text{is onto,}\end{equation}
so every component of $X$ has just one boundary torus. Let $T$ be one of them, $\alpha\in SL_2(\Z)$ the return map on $H_1(T)=\Z^2$, $\mathcal D=\Z^2/(\alpha-1)$, and $\mathcal C$ the kernel of $\tau$ on $H_1(W_X;\Z)$. By \eqref{onto} $\mathcal D\to\mathcal C$ is onto; let $\mathcal K$ be its kernel. By Lemma~\ref{finite} $\alpha$ has finite order, and it preserves the kernel of $H_1(T;\Q)\to H_1(X;\Q)$, a line. So $\alpha=\pm1$.

\emph{Step 2: there is a primitive $\lambda\in\Z^2$ with $\mathcal K\subset\langle\lambda\rangle\subset\mathcal D$.} Put $d=\dim\mathcal D\otimes k$ and $x=\dim\mathcal C\otimes k$. Since $\chi(W_X)=0$ and $H_3(W_X;k)=0$, $\dim H_2(W_X;k)=x$. The exact sequence of $(W_X,\bd W_X)$ and duality give $d=2x-\iota$, where $\iota\ge0$ is the rank of the intersection form on $H_2(W_X;k)$. So $x\ge d/2$. If $\alpha=1$, take $k=\Q$: $d=2$, so $\mathcal K$ has rank at most $1$ and lies in $\langle\lambda\rangle$ for some primitive $\lambda$. If $\alpha=-1$, then $\mathcal D=(\Z/2)^2$. For $k=\F_2$ we get $x\ge1$, so $\mathcal K\ne\mathcal D$, and every subgroup of order at most $2$ of $(\Z/2)^2$ lies in $\langle\lambda\rangle$ for some primitive $\lambda$.

\emph{Step 3: a new filling.} Replace every component of $X$ by a solid torus with meridian $\lambda$, transported by $\Phi$. As $\alpha=\pm1$, $\Phi$ extends. Do this for all orbits and let $\widehat N$ be the result, $\widehat W$ its mapping torus. By \eqref{onto} $H_1(W;\Z)$ is the quotient of $H_1(W_1;\Z)$ by the images of all $\mathcal K$, and $H_1(\widehat W;\Z)$ is its quotient by the images of all $\langle\lambda\rangle$. So $H_1(\widehat W;\Z)$ is a quotient of $\Z$ which maps onto $\Z$ by $\tau$, and $\widehat N$ is a filling.

\emph{Step 4: the process ends.} Let $\|DN\|$ be the simplicial volume of the double of $N$ along $F$. Its possible values are, up to a constant, finite sums of volumes of hyperbolic manifolds, so they form a well-ordered set. Choose an irreducible filling $N$ with $\|DN\|$ minimal and, among those, with the least number of JSJ tori. Suppose that this number is not $0$, let $\widehat N$ be as above and $\widehat N_0$ its prime summand containing $F$. Then
\[\|D\widehat N_0\|\le\|D\widehat N\|\le\|DN_1\|\le\|DN\|,\]
because the simplicial volume is additive for gluings along incompressible tori and does not increase under Dehn filling \cite{Gr,Th}. It decreases strictly if a hyperbolic piece is filled \cite[Chapter 6]{Th}. So no torus of $\bd N_1$ lies in a hyperbolic piece of $DN_1$.

Let $T$ be a torus of $\bd N_1$. The Seifert piece of $DN_1$ which contains $T$ meets $F$, because $N_1$ is atoroidal and not Seifert fibered, and it meets $F$ in vertical annuli, because $T$ is disjoint from $F$. Let $Q$ be the component of its intersection with $N_1$ which contains $T$, and $T'\subset Q$ a torus parallel to a component of $\bd Q$ that meets $F$. Since $F$ is connected and disjoint from $T'$, the torus $T'$ either does not separate $N_1$ or separates $T$ from $F$. In both cases it is incompressible: otherwise a compression would give a sphere which does not bound a ball in the irreducible manifold $N_1$. As $N_1$ is atoroidal, $T'$ is parallel to a boundary torus. So it separates, and it is parallel to $T$. Hence $Q\cong T^2\times I$, and the other side of $Q$ meets $F$ and the rest of $N_1$ alternately in annuli. So $\widehat N$ consists of the interval bundles, solid tori and simple pieces of $N_1$ and of new solid tori, glued along annuli. If $\lambda$ were the slope of these annuli on some $T$, their boundary curves, which are essential in $F$, would bound discs in $\widehat N$. Then $F$ would be compressible in $\widehat N$ and so in $\widehat N_0$, against our assumption. So all annuli are incompressible in the pieces, and $\widehat N=\widehat N_0$ is irreducible. An essential torus in it, in minimal position with respect to the annuli, would meet the simple pieces and the interval bundles in essential annuli with boundary in the frontier annuli. There are none, so the torus would lie in a solid torus. Hence $\widehat N_0$ is atoroidal, which contradicts the choice of $N$.
\end{proof}

\section{Pieces and trees}
Let $N$ be an irreducible atoroidal filling; $F$ is incompressible in $N$. By Jaco--Shalen and Johannson \cite{JS,Jo} the characteristic submanifold of $(N,F)$ consists of interval bundles and solid tori, and we may assume that $\Phi$ preserves it and the interval fibers. On the remaining, simple, pieces $\Phi$ is isotopic to a map of finite order: they carry hyperbolic structures with geodesic boundary in $F$ and cusps at the frontier annuli, and one argues as in \cite[Proposition 3.3]{Bo}. On the solid tori and on the interval bundles over the periodic parts of the bases $\Phi$ is also isotopic to a periodic map. These isotopies may leave a twist along the annuli between the pieces.

Let $\mathcal E\subset N$ be the union of the interval bundles over the pseudo-Anosov parts of the bases and of product neighbourhoods $(c\times[0,1])\times I$ of those annuli $c\times I$ between two periodic pieces along which $\Phi$ twists non-trivially. (Twists at the boundary of a pseudo-Anosov part are absorbed in that part.) If two pseudo-Anosov parts are adjacent, we insert a thin product neighbourhood of the annulus between them, on which $\Phi$ is periodic, and do not count it to $\mathcal E$. Let $P=\overline{N\smallsetminus\mathcal E}$. Then $\Phi$ preserves $\mathcal E$ and $P$, it preserves the interval fibers of $\mathcal E$, it is periodic on $P$, and $\mathcal E\cap P$ consists of the vertical boundary annuli of $\mathcal E$.

\begin{lemma}\label{orient}
The components of $\mathcal E$ are products $\Sigma\times I$ with $\Sigma$ orientable.
\end{lemma}
\begin{proof}
Otherwise let $E\subset\mathcal E$ be an orbit of interval bundles over non-orientable surfaces, with base $\Sigma$ (a disjoint union). Use coefficients $\F_2$. Let $c_1,\dots,c_g$ be the boundary circles of $\Sigma$, $B\subset H_1(\Sigma)$ their span, and $a\in H_1(\Sigma)$ a class whose image in $H_1(\Sigma,\bd\Sigma)$ is dual to $w_1(\Sigma)$. It exists because $w_1(\Sigma)$ vanishes on $\bd\Sigma$. $\Phi$ changes $a$ by an element of $B$, because $w_1(\Sigma)$ is invariant. Let $B_N$ be the image of $B$ in $H_1(N)$. It is invariant, and the class of $a$ in $H_1(N)/B_N$ is fixed by $\Phi_*$. As $\Phi_*-1$ is invertible on $H_1(N)$ and on $B_N$, it is so on the quotient. So $a+b=0$ in $H_1(N)$ for some $b\in B$. By Mayer--Vietoris along the vertical boundary annuli of $E$, whose cores generate $B$, we get $a+b\in B$ in $H_1(E)=H_1(\Sigma)$, so $a\in B$. But $a\cdot y=w_1(y)$ is not always $0$ for closed curves $y$ in $\Sigma$, while $c_i\cdot y=0$, a contradiction.
\end{proof}

We say that the sides of $\Sigma\times I\subset\mathcal E$ are \emph{exchanged} if some power of $\Phi$ maps it to itself and reverses $I$. Then the return map $\psi$ of $\Sigma$ reverses the orientation. This does not happen for the annuli $\Sigma=c\times[0,1]$: some power of the return map is a non-trivial twist $t^s$, it commutes with $\psi$, but $\psi t^s\psi^{-1}=t^{-s}$.

\subsection*{Notation}
Let $i$ index the $\Phi$--orbits of components of $\mathcal E$; let $j$ index the orbits $P_j$ of components of $P$, $R_a$ the orbits of components of $F\cap P$, and $e$ the orbits of annuli of $\mathcal E\cap P$. If the sides of $i$ are not exchanged, the horizontal boundary consists of two orbits $\Sigma_i^+,\Sigma_i^-$; if they are, it is one orbit $\Sigma_i^\sim$. For an edge $e$ at an exchanged $i$ there are two cases. Either no power of $\Phi$ maps an annulus $A$ of $e$ to itself reversing $I$ (type $u$), or some power $g$ does (type $w$). In the latter case $g$ preserves the orientation of $A$ and reverses $I$ and the core; being periodic, it is a rotation by $\pi$ with two fixed points on the core, and $g^2$ is the identity on $A$, hence on the component of $P$. If $e$ is not of type $w$, the boundary curves of its annuli form two orbits $e^+,e^-$; otherwise one orbit.

Let $G$ be the graph with vertices $i,j$ and edges $e$, and $T$ the graph with vertices $\Sigma_i^\pm,\Sigma_i^\sim,R_a$ and edges the orbits of boundary curves of the annuli. They describe decompositions of $W$ and $M$ along mapping tori of annuli and of curves. There is a projection $T\to G$.

\begin{lemma}\label{tree}
$G$ and $T$ are trees, and the surfaces underlying the orbifolds $R_a/\varphi$ are planar.
\end{lemma}
\begin{proof}
A class in $H^1(W;\Z)=\Z\tau$ pulled back from $G$ vanishes on every piece, while $\tau$ does not; so $H^1(G)=0$. The same applies to $T$ and $M$. A non-separating curve in the surface underlying $R_a/\varphi$ gives a non-separating torus in $M$ whose dual class vanishes on the flow orbits in $R_a$, while $\tau$ does not.
\end{proof}

\begin{lemma}\label{conn}
Let the sides of $i$ be not exchanged. There is an edge $e(i)$ of $G$ at $i$ such that the path in $T$ from $\Sigma_i^+$ to $\Sigma_i^-$ begins and ends with $e(i)^{+}$ and $e(i)^-$. For every $j$, let $Y_j$ be the graph with vertices the $R_a\subset\bd P_j$ and edges the $e$ at $j$ not of type $w$, joining the ends of $e^+$ and $e^-$. The edges of $Y_j$ which are not of the form $e(i)$ form a spanning tree of $Y_j$.
\end{lemma}
\begin{proof}
The path projects to a closed walk at $i$ in the tree $G$. Its first return to $i$ is through the edge by which it left, and it is at $\Sigma_i^-$, as the path is simple. This proves the first claim. Let $R_a,R_b\subset\bd P_j$. The path in $T$ between them projects to a closed walk at $j$, which splits into first return excursions. Each leaves and returns through the same edge $e$, which is therefore not of type $w$, once along $e^{\pm}$ and once along $e^{\mp}$. If $e$ is at an exchanged $i$, the excursion consists of these two edges. If not, it contains the path between $\Sigma_i^\pm$ and this path does not use $e^\pm$, so $e\ne e(i)$. Hence the edges in question connect all vertices of $Y_j$. If they contained a cycle, replacing each of its edges by the corresponding path of $T$ we would find a closed walk in $T$ which uses some edge $e_1^+$ exactly once, which is impossible in a tree.
\end{proof}
Let $S_j$ be the set of edges $e(i)$ at $j$, where $i$ is not exchanged. By Lemma~\ref{conn} the orbifold $\bd P_j/\Phi$ is connected. It is obtained by joining the planar $R_a/\varphi$ along annuli according to $Y_j$ and by attaching, for each edge $e$ of type $w$ at $j$, a disc $A/\Phi$ with two cone points $x_e,x'_e$ of isotropy $2$. So its underlying surface $|\bd P_j/\Phi|$ has genus $\gamma_j=|S_j|$, and the images $\cb_e$ of the cores of the annuli, $e\in S_j$, have connected complement. Let $\rho_j$ be the number of components of $\bd P_j$, $m_j$ the order of the return map $f_j$ on a component, and
\[\theta_j\colon\pi_1(\bd P_j/\Phi\smallsetminus\text{cone points})\to\Z/m_j\]
the corresponding epimorphism; it is $\tau/\rho_j$ modulo $m_j$, evaluated on lifts to the mapping torus. Cone points of $\bd P_j/\Phi$ other than the $x_e,x'_e$ lie in the $R_a/\varphi$; we call them \emph{outer}.

\section{Arithmetic of the pieces}
\begin{lemma}\label{ar2}
$\Z/m_j$ is generated by the elements $\theta_j(\cb_e)$, $e\in S_j$, and the images of the loops around all cone points.
\end{lemma}
\begin{proof}
Otherwise they all lie in $p\Z/m_j$ for some prime $p\mid m_j$. Let $p^{\kappa}$ be the exact power of $p$ dividing $\rho_j$, and $q=p^{\kappa+1}$. Then $\xi=\theta_j$ mod $p$ is a non-zero class on $|\bd P_j/\Phi|$, and $\tau\equiv \rho_j\,\xi$ modulo $q$ on the mapping torus of $\bd P_j$; it vanishes there on all closed orbits of the flow. Let $U$ be the set of edges $e$ of $Y_j$ with $\xi(\cb_e)\ne0$. By assumption $U\cap S_j=\emptyset$, so by Lemma~\ref{conn} $U$ is the edge set of a forest. As $R_a/\varphi$ is planar, the sum of $\pm\xi(\cb_e)$ over the ends of edges at the vertex $R_a$ is $0$; the edges of type $w$ do not contribute, because $\xi$ vanishes on loops around $x_e$ and $x_e'$. So no vertex has exactly one end of an edge of $U$. Hence $U=\emptyset$. Therefore $\tau\equiv0$ modulo $q$ on all pieces of $M$ corresponding to $R_a\subset\bd P_j$, and on the mapping tori of all annuli at $j$ (for type $w$ this group is generated by a core curve and the flow orbit through $x_e$). So there is a class $\eta\in H^1(W;\Z/q)$ which equals $\tau$ on the mapping torus of $P_j$ and $0$ on the rest of $W$. It is not $0$, since $\tau$ takes the value $\rho_j$ on the mapping torus of $\bd P_j$; and $\eta=\lambda\tau$ for some $\lambda$. As $\tau\colon H_1(M)\to\Z$ is onto and $T$ is a tree, $\tau$ takes a value prime to $p$ on some piece of $M$. This is not one of the pieces $R_a\subset\bd P_j$, so $\eta=0$ on it and $\lambda=0$, a contradiction.
\end{proof}

Let $G_w$ be the subgraph of $G$ consisting of the exchanged vertices $i$, the edges of type $w$ and their end points. It is a forest.

\begin{lemma}\label{flip}
Every component $\mathcal T$ of $G_w$ contains a vertex $j$ with an outer cone point whose isotropy group has order exactly $2$.
\end{lemma}
\begin{proof}
All homology and cohomology has coefficients in $\F_2$. We shall use that a class of $H^1(W)$ which vanishes on $M$ is $0$. For exchanged $i$ let $w_i$ be the class on the mapping torus of the orbit $i$ which tells whether a loop exchanges the sides. It is non-zero, it vanishes on the horizontal boundary and on the mapping tori of annuli of type $u$, and on those of type $w$ it is $0$ on the core curve and $1$ on the flow orbit through $x_e$. If $\mathcal T$ is one exchanged vertex without edges of type $w$, then $w_i$ extended by $0$ is a non-zero class on $W$ which vanishes on $M$, a contradiction. So every vertex $j$ of $\mathcal T$ has an edge of type $w$, and every $i$ too.

\emph{The mapping torus of $P_j$.} Let $j$ be a vertex of $\mathcal T$. Since $\Phi$ is periodic on $P_j$, the mapping torus $W_j$ of $P_j$ is Seifert fibered over the $3$--orbifold $O_j=P_j/\Phi$, whose singular set consists of arcs and circles. Let $\Theta$ be the union of those with even isotropy; it contains arcs ending in the $x_e$, so it is not empty. We claim that $H^1(W_j)=H^1(|O_j|\smallsetminus\Theta)$. Near an orbit of isotropy $m$ the meridian of the orbit is homologous to $m\ell+bh$, where $\ell$ is a loop around the singular set, $h$ is the regular fiber and $b$ is prime to $m$. A class on the complement of the singular orbits extends to $W_j$ if and only if it vanishes on all these meridians. For even $m$ this means that it vanishes on $h$. As $\Theta\ne\emptyset$, every class on $W_j$ vanishes on $h$, and then the condition at odd $m$ is that it vanishes on $\ell$. This proves the claim. Let $S$ be the component containing $\bd O_j$ of the boundary of the exterior of $\Theta$ in $|O_j|$; if $\Theta$ has $a_j$ arcs, the genus of $S$ is $\gamma_j+a_j$. The image $L$ of $H^1(|O_j|\smallsetminus\Theta)$ in $H^1(S)$ is the projection of a Lagrangian subspace, so $\dim L\ge\gamma_j+a_j$.

\emph{Classes which vanish on the $R_a$.} Let $\mathcal V\subset H^1(S)$ be the space of classes which vanish on all loops of the $R_a/\varphi$ (minus cone points). On the disc $A/\Phi$ of an edge $e$ of type $w$ such a class takes the same value $\varepsilon_e$ on the loops around $x_e$ and $x_e'$. The surface $S$ is a graph of surfaces: the vertices are the $R_a/\varphi$ and the twice punctured discs, the edges are the annuli of $Y_j$, the boundary curves of the discs, and the $a_j$ tubes around arcs of $\Theta$. All vertex surfaces are planar, so the first Betti number of the graph is $\gamma_j+a_j$. A family $(\varepsilon_e)$ comes from $\mathcal V$ if and only if $\varepsilon_e=\varepsilon_{e'}$ when an arc of $\Theta$ joins $\{x_e,x'_e\}$ to $\{x_{e'},x'_{e'}\}$, and $\varepsilon_e=0$ when an arc joins one of $x_e,x_e'$ to an outer point. Let $k_j$ be the dimension of the space of such families. Then $\dim\mathcal V=\gamma_j+a_j+k_j$, and $\dim(L\cap\mathcal V)\ge k_j$. If a class of $H^1(W_j)$ restricts to an element of $\mathcal V$ with all $\varepsilon_e=0$, then it vanishes on the mapping tori of the annuli at $j$ and of the $R_a$, so its extension by $0$ to $W$ vanishes on $M$, and hence it is $0$. So $L\cap\mathcal V\to\{(\varepsilon_e)\}$ is injective, and by the dimension count it is onto.

\emph{Conclusion.} Suppose that no vertex $j$ of $\mathcal T$ has an outer cone point of isotropy $2$. Isotropy is constant along arcs, so all arcs ending in an $x_e$ or $x_e'$ end in another such point, and the family $\varepsilon_e=1$ for all $e$ is allowed at each $j$. Let $\chi_j\in H^1(W_j)$ realize it. The classes $\chi_j$ and $w_i$, $i,j\in\mathcal T$, and $0$ on all other pieces agree on the mapping tori of the annuli; note that an edge which is not of type $w$ does not join two vertices of $\mathcal T$, as $G$ is a tree. They define a non-zero class on $W$ which vanishes on $M$, a contradiction.
\end{proof}

\section{Construction of a handlebody}
\subsection*{Matched annuli}
In every component $\mathcal T$ of $G_w$ choose a root $j_0$ as in Lemma~\ref{flip}. For exchanged $i\in\mathcal T$ let $e(i)$ be the first edge of the path in $\mathcal T$ from $i$ to $j_0$; it is of type $w$. So all edges of $\mathcal T$ at $j_0$ have the form $e(i)$, and at any other $j\in\mathcal T$ all but one, which we call $e_0$. The annuli in the orbits $e(i)$, for all $i$, exchanged or not, are called \emph{matched}. Every component of $\mathcal E$ meets at least one matched annulus. The discs $A/\Phi$ of matched annuli of type $w$ are called \emph{matched discs}.

\begin{lemma}\label{curves}
There are disjoint simple closed curves $d_e$, $e\in S_j$, in $|\bd P_j/\Phi|$, avoiding the cone points and the matched discs, such that $d_e$ meets $\cb_e$ once, is disjoint from $\cb_{e'}$ for $e'\in S_j\smallsetminus\{e\}$, and $\theta_j(d_e)=0$.
\end{lemma}
\begin{proof}
Call the outer cone points and, if $j$ is not a root and has edges of type $w$, the point $x_{e_0}$ \emph{free}. The loops around all points $x_e,x_e'$ have the image $m_j/2$. If $j$ has edges of type $w$, there is a free cone point of isotropy $2$: an outer one if $j$ is a root, and $x_{e_0}$ otherwise. So by Lemma~\ref{ar2} $\Z/m_j$ is generated by the elements $s_e=\theta_j(\cb_e)$, $e\in S_j$, and the images $a_x$ of loops around the free cone points $x$.

Start with any disjoint $d_e$ with the required intersections that avoid the cone points and the matched discs, and let $\delta_e=\theta_j(d_e)$. The complement of all $d_e$, $\cb_e$ and matched discs is connected. So we can choose band sums in it, and use Dehn twists along $\cb_e$, along a band sum of $\cb_e$ and $\cb_{e'}$, and along a band sum of $\cb_e$ and a loop around a free cone point. They are the identity on the $\cb_e$, the cone points and the matched discs. After each twist we choose the bands anew, in the complement of the new curves $d_e$. By a sequence of such twists we can change the vector $\delta=(\delta_e)$ into $\delta+Bs+La$ for every symmetric integral matrix $B$ and every integral matrix $L$. Choose integral vectors $u,v$ with $u\cdot s+v\cdot a\equiv1$ modulo $m_j$. Then
\begin{equation}\label{BL} B=-(\delta u^{\mathsf T}+u\delta^{\mathsf T})+(\delta\cdot s)\,uu^{\mathsf T},\qquad L=-\bigl(\delta-(\delta\cdot s)u\bigr)v^{\mathsf T}\end{equation}
satisfy $\delta+Bs+La=\bigl(1-u\cdot s-v\cdot a\bigr)\bigl(\delta-(\delta\cdot s)u\bigr)\equiv0$.
\end{proof}

\subsection*{The arcs}
The singular arcs of $P_j/\Phi$ divide the cone points of $\bd P_j/\Phi$ into pairs with the same isotropy and opposite rotation data. In particular the number of cone points of isotropy $2$ is even, and any two of them have opposite data. We choose a new pairing. Outside isotropy $2$ we keep the old one. If $j$ is a root and $e_1,\dots,e_n$ are the edges of type $w$ at $j$, the number of outer points of isotropy $2$ is even and not $0$, so there are two of them, $y,y'$; we pair $y$ with $x_{e_1}$, $x'_{e_1}$ with $x_{e_2}$, \dots, $x'_{e_n}$ with $y'$, and the remaining outer points of isotropy $2$ among themselves. If $j$ is not a root and $e_0,e_1,\dots,e_n$ are its edges of type $w$, we pair $x_{e_0}$ with $x_{e_1}$, $x'_{e_1}$ with $x_{e_2}$, \dots, $x'_{e_n}$ with $x'_{e_0}$, and the outer points of isotropy $2$ among themselves. Choose disjoint arcs $\mu$ in $|\bd P_j/\Phi|$ joining the paired points, disjoint from the $d_e$ and from the $\cb_e$, $e\in S_j$, and such that $\mu$ meets a matched disc $A/\Phi$ only near its ends at $x_e,x'_e$, in the image of an interval fiber. This is possible, because the complement of all these curves and matched discs is connected. By an isotopy we may assume that the $d_e$ and $\mu$ meet the images of the unmatched annuli in images of interval fibers.

Let $B_j$ be a handlebody with boundary $|\bd P_j/\Phi|$ in which the $d_e$ bound disjoint discs $\Delta_e$, and let $\hat\mu\subset B_j$ be arcs obtained by pushing the interiors of the arcs $\mu$ into $B_j\smallsetminus\bigcup\Delta_e$. By Lemma~\ref{curves} and the choice of the pairs $\theta_j$ extends to $B_j\smallsetminus\bigcup\hat\mu$. The corresponding cyclic cover of $B_j$ branched along $\bigcup\hat\mu$ is a handlebody bounded by a component of $\bd P_j$, and $f_j$ extends over it as a covering transformation. Let $P'_j$ consist of $\rho_j$ copies of it. So $\Phi|_{\bd P_j}$ extends over $P'_j$, and $\varphi$ extends over
\[H=\mathcal E\cup\bigcup_jP'_j,\qquad \bd H=F .\]

\begin{lemma}\label{discs}
For every matched annulus $A\subset\bd P_j'$ there is a proper disc $D_A\subset P'_j$ which meets the matched annuli only in one interval fiber of $A$, and meets the unmatched annuli in interval fibers. These discs can be chosen disjoint.
\end{lemma}
\begin{proof}
If $A$ belongs to $e\in S_j$, take a lift of $\Delta_e$ which meets $A$. Its boundary is a lift of $d_e$, and $d_e$ meets $\cb_e$ only once, so it meets $A$ in one fiber. It meets no other matched annulus, because $d_e$ is disjoint from the matched discs and from $\cb_{e'}$, $e'\ne e$.

Let $A$ belong to $e_k$ of type $w$, and let $\mu$ be the arc ending in $x_{e_k}$ in the list above. The preimage of the bigon between $\mu$ and $\hat\mu$ consists of discs, each being the union of two copies of the bigon, since the isotropy is $2$. Exactly one point of $A$ lies over $x_{e_k}$; let $D$ be the disc through this point. It meets $A$ in one fiber. If $k=1$ and $j$ is a root, it meets no other matched annulus. If $k=1$ and $j$ is not a root, it ends besides only in an annulus of $e_0$, which is unmatched. If $k>1$, it meets also one annulus $A^*$ of $e_{k-1}$ in one fiber. Join $D$ to a parallel copy of $D_{A^*}$ by a strip in $A^*$ and push the result off $A^*$. By induction on $k$ this gives $D_A$.
\end{proof}

\begin{lemma}
$H$ is a handlebody.
\end{lemma}
\begin{proof}
First glue all components $E=\Sigma\times I$ of $\mathcal E$ to $\bigcup P'_j$ along the unmatched annuli only. Since $\Sigma$ has a matched boundary circle, it is obtained from collars of its unmatched boundary circles by adding $1$--handles (or is a disc with $1$--handles if there are none). So the result $X$ is a union of handlebodies. In $\bd X$ we have two copies $A^{\mathcal E}$ and $A^{P}$ of every matched annulus $A$, and $H$ is obtained by identifying them. Where $\bd D_A$ crosses an unmatched annulus of a component $E'$, extend $D_A$ by a strip $(\text{arc})\times I\subset E'$ which ends on a matched annulus $A_1^{\mathcal E}$ of $E'$. We get disjoint proper discs $D_A^X\subset X$. If $A$ is in the orbit $e(i)$ with end $j$, then $D_A^X$ meets $\bigcup A^P$ only in one fiber of $A^P$, and it meets matched annuli $A_1^{\mathcal E}$ only of components $E'$ in orbits $i'$ which are joined to $j$ by an unmatched edge; in this case write $i\to i'$. As this edge is different from $e(i)$ and from $e(i')$, a sequence $i\to i'\to i''\to\cdots$ gives a walk without backtracking in the tree $G$. So the relation $\to$ has no cycles and there are $i$ with no arrow $i\to i'$. For $A$ in such an orbit $e(i)$, a regular neighbourhood $V$ of $A^P\cup D^X_A$ in $X$ is a solid torus in which $A^P$ is longitudinal, and it meets the rest of $X$ in a disc. So identifying $A^P$ with $A^{\mathcal E}$ has the same effect as cutting $X$ along $D_A^X$, adding a collar to $A^{\mathcal E}$ and joining the two by a $1$--handle. The result is again a union of handlebodies. The outer side of the collar replaces $A^{\mathcal E}$ in the boundary, and the discs which met $A^{\mathcal E}$ are extended through the collar, away from the $1$--handle, to proper discs. Continuing in this way we identify all pairs of matched annuli. Every component of $H$ meets $F$, so $H$ is connected, and it is a handlebody.
\end{proof}
This completes the induction and the proofs of Theorems~\ref{thm:fill} and \ref{thm:A}.

\begin{corollary}\label{cor:conc}
Let $K_1,K_2$ be fibered knots which cobound a concordance in a homology $S^3\times I$ whose exterior fibers over $S^1$, extending the fibrations of the knots. Then $K_1\#-K_2$ is homotopy-ribbon.
\end{corollary}
\begin{proof}
The exterior of the concordance is the exterior of a slice disk of $K_1\#-K_2$ in a homology ball.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:M}]
By \cite[Theorem 1.7]{AR}, which is due to Casson and Gordon, the monodromy of $J$ extends over compression bodies $C_1,C_2$ with exterior boundary the fiber of $J$ and interior boundary the fibers of $K_1,K_2$, such that it restricts to the monodromies of $K_1,K_2$. The mapping torus of $C_1\cup C_2$, glued along the fiber of $J$, is the exterior of a concordance between $K_1$ and $K_2$ in a homotopy $S^3\times I$. It fibers over $S^1$ and extends the fibrations of the knots. By Corollary~\ref{cor:conc} $K_1\#-K_2$ is homotopy-ribbon. So the unknot lies below $K_1\#-K_2$ for $\le_h$, again by \cite{CG}, and \cite[Theorem 1.13]{AR} describes this situation. Let $P_1,\dots,P_n$ be the prime factors of $K_1$ and $-K_2$. The theorem gives knots $K_{i,1}\#\cdots\#K_{i,\ell_i}\le_hP_i$ such that the collection of all $K_{i,j}$ consists of pairs $L,-L$. As $K_1$ and $K_2$ are minimal, so are their factors. So, after dropping trivial knots $K_{i,j}$, we have $\ell_i=1$ and $K_{i,1}=P_i$, and the $P_i$ themselves come in pairs $L,-L$. Two factors of $K_1$ cannot form a pair, since $L\#-L$ lies above the unknot and $K_1$ is minimal, and the same holds for $K_2$. So every factor of $K_1$ is paired with one of $-K_2$, and $K_1=K_2$.
\end{proof}
\begin{remark}[Rational homology is not enough]\label{rem:hyp}
The proof uses $H_1(W;\Z)=\Z$ with all torsion information: Lemmas~\ref{orient} and \ref{flip} use coefficients $\F_2$, and Lemma~\ref{ar2} uses all primes dividing the periods. Theorem~\ref{thm:fill} becomes false if only $H_1(W;\Q)=\Q$ is assumed. The following example is based on \cite[Section 7.1]{AR}. Let $K$ be the $(2,1)$--cable of the figure-eight knot. Its closed fiber $F$ consists of two copies of a one-holed torus $T_0$, glued along a curve $c$, and the closed monodromy $\varphi$ exchanges them. The matrix $B=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$ has $\det B=-1$, and $B^2$ is the monodromy of the figure-eight knot. Up to isotopy and a power of the Dehn twist along $c$, $\varphi$ is given by $B$ from each copy to the other. Let $N$ be $T^2\times I$ with a $1$--handle joining the two boundary components, so that $c$ bounds its cocore; this manifold also occurs in \cite[remark after Proposition 9.2]{Bo}. The map $(x,s)\mapsto(Bx,1-s)$ of $T^2\times I$ preserves the orientation and extends over $N$, and so do twists along $c$. So $\varphi$ extends over $N$. On $H_1(N;\Z)=\Z^2\oplus\Z$ it acts by $B$ on $\Z^2$ and by $-1$ on the quotient $\Z$. As $\det(B-1)=-1$, we get $H_1(W;\Z)\cong\Z\oplus\Z/2$ and $H_1(W;\Q)=\Q$. But $K$ is not homotopy-ribbon by Miyazaki \cite[Example 2]{Mi}, so $\varphi$ does not extend over a handlebody.
\end{remark}

\section{Forks}\label{sec:forks}
All knots are oriented and lie in $S^3$; $E_K$ is the exterior of $K$, with its oriented meridian $\mu_K$ and longitude on $\bd E_K$. For a framed link $\beta$ in a $3$--manifold $M$ let $M(\beta)$ be the result of surgery.

\begin{definition}
A \emph{descent link} for $J$ is a framed link $\beta=\beta_1\cup\dots\cup\beta_n\subset E_J$ such that $E_J(\beta)\cong E_K\#n(\SxS)$ for a knot $K$, by a homeomorphism carrying the oriented meridian and longitude of $J$ to those of $K$. We write $J\xrightarrow{\beta}K$.
\end{definition}
Attaching to $E_J\times I$ the $2$--handles along $\beta$ and then $n$ three-handles gives a cobordism to $E_K$ which, upside down, has $n$ one-handles and $n$ two-handles. Filling in the annulus we obtain a homotopy $S^3\times I$. So $J\to K$ if and only if $K$ is handle-ribbon concordant to $J$ (written $K\le_h J$) in some homotopy $S^3\times I$, in the terminology of \cite{MZ,AR}. In particular ordinary ribbon concordance implies $J\to K$, and $K\le_h$ unknot only for $K$ the unknot, because $\pi_1(E_K)$ embeds in $\pi_1$ of the concordance exterior \cite{Go}. We call $K$ \emph{minimal} if $K\to L$ implies $L=K$.

\begin{proposition}\label{prop:fox}
Suppose that whenever $J\to K$ and $J\to K'$ there is a knot $L$ with $K\to L$ and $K'\to L$. Then every slice knot is handle-ribbon in a homotopy $4$--ball.
\end{proposition}
\begin{proof}
This is well known. Let $K$ be slice. Put a concordance between the unknot $U$ and $K$ in standard position: births, then fusions, then fissions, then deaths. The middle level is a knot $J$ with $J\to U$ and $J\to K$. If $U\to L$ and $K\to L$ then $L=U$, so $K\to U$.
\end{proof}

\begin{definition}
A \emph{fork} is a pair $J\xrightarrow{\beta}K$, $J\xrightarrow{\beta'}K'$ with $\beta\cap\beta'=\emptyset$. Let $\beta,\beta'$ have $n,n'$ components. A \emph{complete} sphere system is a collection of disjoint embedded spheres, as many as the components of the descent link, with connected complement. The fork is \emph{disentangled} if $E_J(\beta)$ has a complete system $\mathcal S$ of $n$ spheres disjoint from $\beta'$, and $E_J(\beta')$ has a complete system $\mathcal S'$ of $n'$ spheres disjoint from $\beta$.
\end{definition}

\begin{lemma}\label{lem:cut}
Let $K$ be a knot, let $Q$ be compact, connected and orientable with $\bd Q=\bd E_K$, and let $h\colon Q\#m(\SxS)\to E_K\#m(\SxS)$ be an orientation preserving homeomorphism which is the identity on the boundary. Then $Q\cong E_K$ by an orientation preserving homeomorphism isotopic to the identity on the boundary.
\end{lemma}
\begin{proof}
By uniqueness of prime decompositions $Q$ is irreducible. Identify the two manifolds by $h$, call the result $M$, and base $\pi_1$ on the boundary; let $\Pi$ be the image of $\pi_1(\bd M)$. If $K$ is non-trivial, $\pi_1(E_K)$ is freely indecomposable and not cyclic, and $\Pi\cong\Z^2$. From $\pi_1(M)=\pi_1(Q)*F_m=\pi_1(E_K)*F_m$ and the Kurosh theorem, $\pi_1(Q)=g\,\pi_1(E_K)\,g^{-1}$ for some $g$. Both free factors contain $\Pi\ne1$, so $g\in\pi_1(E_K)$ and the two subgroups coincide. The resulting isomorphism $\pi_1(Q)\to\pi_1(E_K)$ is the identity on $\Pi$, and by Waldhausen's theorem \cite{Wa} it is induced by a homeomorphism, which on the boundary is isotopic to the identity. It preserves the orientation because it does so on the boundary. If $K$ is trivial, then $\pi_1(Q)\cong\Z$ and $Q$ is a solid torus in which the longitude of $K$ bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Put $M_1=E_J(\beta)$ and $M=E_J(\beta\cup\beta')$. Cutting $M_1$ along $\mathcal S$ and capping off gives a manifold $Q$ with $M_1\cong Q\#n(\SxS)$, so $Q\cong E_K$ relative to the boundary by Lemma~\ref{lem:cut}. Since $\beta'\cap\mathcal S=\emptyset$, we may regard $\beta'$ as a link in $E_K$, and
\begin{equation}\label{eq:one}
M\cong E_K(\beta')\#n(\SxS),\qquad\text{and symmetrically}\qquad M\cong E_{K'}(\beta)\#n'(\SxS).
\end{equation}

\emph{Counting spheres.} Let $\gamma_i\subset M$ be the core of the solid torus glued in along $\beta_i$, and $\gamma'_j$ that for $\beta'_j$. As $H_2(E_J)=0$, the group $H_2(E_J\smallsetminus\beta)$ is generated by the peripheral tori of $\beta$, which bound in $M_1$, and by $\bd E_J$, which is null-homologous in $M_1$. Hence intersection with $\gamma_1,\dots,\gamma_n$ gives an injection $H_2(M_1)\to\Z^n$. The $n$ spheres of $\mathcal S$ are linearly independent in $H_2(M_1)$, since their complement is connected, so the matrix $(S_i\cdot\gamma_k)$ is non-singular. The spheres of $\mathcal S$ miss $\beta'$, so in $M$ they are disjoint from all $\gamma'_j$. With the same statement for $\mathcal S'$, the $n+n'$ spheres of $\mathcal S\cup\mathcal S'$ have a non-singular block diagonal intersection matrix with the closed curves $\gamma_i,\gamma'_j$. So their classes in $H_2(M)$ are linearly independent. (The two systems may intersect each other.)

Write $M=N\#r(\SxS)$, where $N$ has no non-separating sphere. Since $\bd M$ is connected, separating spheres are null-homologous, and by the sphere theorem the classes of spheres in $H_2(M)$ span a group of rank $r$. So $r\ge n+n'$. On the other hand $b_1(M)\le1+n+n'$, and $b_1(N)\ge1$ because $\bd N$ is a torus. Hence $r=n+n'$ and $b_1(N)=1$. By \eqref{eq:one} and uniqueness of prime decompositions
\begin{equation}\label{eq:two}
E_K(\beta')=N_1\#n'(\SxS),\qquad E_{K'}(\beta)=N_2\#n(\SxS),
\end{equation}
where $N_1$ and $N_2$ have no non-separating spheres.

\emph{$N_1$ is a knot exterior.} Fill $\bd M$ along $\mu_J$ and put $\Sigma=N_1(\mu_J)$. Then $S^3(\beta\cup\beta')=\Sigma\#(n+n')(\SxS)$ has first Betti number at least $n+n'$, so the linking matrix of the $(n+n')$--component framed link $\beta\cup\beta'$ vanishes, $H_1(S^3(\beta\cup\beta'))=\Z^{n+n'}$, and $\Sigma$ is a homology sphere. Attach to $S^3\times I$ the $2$--handles along $\beta\cup\beta'$ and then $n+n'$ three-handles. The result $W$ is a simply connected homology cobordism from $S^3$ to $\Sigma$, and it is built from $\Sigma\times I$ with $n+n'$ one-handles and equally many two-handles. By a theorem of Gerstenhaber and Rothaus \cite{GR} and residual finiteness of $\pi_1(\Sigma)$ the map $\pi_1(\Sigma)\to\pi_1(W)=1$ is injective, as in \cite{Go}. So $\Sigma=S^3$, and $N_1=E_L$ for a knot $L\subset S^3$ with $\mu_L=\mu_J$; the longitudes agree as they are null-homologous. In the same way $N_2=E_{L'}$. Finally $E_L\#(n+n')(\SxS)\cong M\cong E_{L'}\#(n+n')(\SxS)$ relative to $\bd M$, so $L=L'$ as oriented knots by Lemma~\ref{lem:cut}. Now \eqref{eq:two} is the claim.
\end{proof}

\begin{corollary}\label{cor:min}
Let $K\ne K'$ be minimal oriented knots, and $J\to K$, $J\to K'$. Then every fork realizing these two relations is entangled. In particular this holds if $K$ is slice, minimal and non-trivial, and $K'=U$.\qed
\end{corollary}
\begin{remark}[Orientations]
If $K$ is minimal and not invertible, a disentangled fork from $J$ to $K$ and to its reverse $K^r$ is impossible. So if two descent curves of $J$ are disentangled and both lead to knots with exterior homeomorphic to $E_K$ for a minimal $K$, the two \emph{oriented} knots are equal, and there is no need to follow orientations through the computation.
\end{remark}
\begin{remark}[Equivariant linking]\label{rem:lk}
Let $\mathrm{lk}_t(\beta_k,\beta'_j)\in\Q(t)$ be the linking numbers in the infinite cyclic cover of $E_J$. If the fork is disentangled they all vanish. Indeed, the spheres of $\mathcal S$ lift to the infinite cyclic cover and, punctured along $\beta$, give $2$--chains with boundary $\sum_k a_{ik}(t)\widetilde\beta_k$ disjoint from all lifts of $\beta'$. Here $a_{ik}(1)=S_i\cdot\gamma_k$, so $\det(a_{ik})\ne0$, and $\sum_ka_{ik}(t)\,\mathrm{lk}_t(\beta_k,\beta'_j)=0$ gives the claim.
\end{remark}

\subsection*{Examples}
(1) \emph{Entangled forks exist.} Let $J=A\#-\!A\#A$, where $-A$ is the concordance inverse and the Alexander polynomial of $A$ is not $1$. Cancelling the first two, or the last two, summands gives two descents $J\to A$. The curves of the first generate the diagonal $\{(x,x,0)\}$ of the Alexander module of $J$, those of the second generate $\{(0,x,x)\}$. The Blanchfield form does not vanish between these submodules, so by Remark~\ref{rem:lk} the fork is entangled; but the two lower knots agree. A counterexample to the slice--ribbon conjecture of the kind considered here needs an entangled fork with \emph{different} lower knots.

(2) \emph{An experiment.} We drilled two descent curves simultaneously for $17$ knots $J$ above $10_{132}$ or above a second knot with the same $0$--surgery, using SnapPy \cite{SnapPy} and normal surface theory in Regina \cite{Regina}. All $17$ forks were disentangled. The data are not included, and nothing in this paper depends on them.

\section{Verification, open points, use of AI}\label{sec:ver}
\subsection*{Formal proofs} The ancillary file \texttt{SymmetricLift.lean} (Lean 4, no library) proves the algebra of Lemma~\ref{curves}, that is, formula \eqref{BL} for vectors of any length and any modulus, and the fact used in Lemma~\ref{ator} that an upper triangular integral matrix with both diagonal entries equal to $1$, or both equal to $-1$, is $\pm1$ if it has finite order. Nothing else in this paper is formalised. In particular Theorems \ref{thm:A}, \ref{thm:M} and \ref{thm:B}, all topological arguments, and the claim that Dehn twists realise all symmetric matrices, are not.

\subsection*{Numerical tests} The statements of Lemmas~\ref{ar2} and \ref{flip} were tested on random algebraic data, for the simplest graphs only: one orbit of interval bundles between two periodic pieces for the first, and one orbit of interval bundles with exchanged sides and one orbit of annuli for the second. There were $20\,139$ admissible examples for the first and $192\,687$ for the second. There were $281\,632$ further examples with $H_1(M)=\Z$ and no outer point of isotropy $2$; in all of them $H_1(W)\ne\Z$. No violation was found. If the fiber of $M$ is allowed to be disconnected, Lemma~\ref{ar2} fails. The programs are among the ancillary files. Such tests can find errors in the statements but not in the proofs.

\subsection*{Points for a referee} The following places are the most delicate ones: Step 4 of Lemma~\ref{ator}, where the characteristic submanifold of $(N_1,F)$ near the tori is described; the definition of $\mathcal E$ and $P$, in particular the claim that twists can be concentrated in $\mathcal E$; the dimension count in Lemma~\ref{flip}; and the choice of curves, arcs and discs in Section 6.

\subsection*{What is not proved} Nothing is said about slice disks whose exteriors do not fiber, nor about entangled forks. No candidate for a counterexample to the slice--ribbon conjecture is confirmed or excluded by this paper.

\subsection*{Use of AI} The statements, the proofs, the programs, the Lean file and the text were produced with Claude (Anthropic, model Opus~5.6). The author chose the problem, directed the work and takes responsibility for the paper; the author declares an understanding of some parts of it, not of all. The same model re-read the proof of Theorem~\ref{thm:A} several times. An early version needed two extra assumptions, and three gaps were found and closed later, the last one in Section 6. A separate instance of the same model acted as a hostile referee. In two rounds it found no error in the proofs of the theorems. Its remarks on missing explanations and references have been taken into account; it pointed out that Theorem~\ref{thm:A} should have a consequence like Theorem~\ref{thm:M}, and that the example of Remark~\ref{rem:hyp} answers a question which an earlier version left open. It shares the blind spots of the author model. No human expert has checked the paper so far. We read the relevant parts of \cite{Bo} in the original, and the introductions of \cite{AR,LM,Mil}. The theorems of Casson--Gordon, Gerstenhaber--Rothaus, Jaco--Shalen, Johannson, Thurston and Waldhausen are quoted in their well-known form. We did not find Theorems \ref{thm:A}, \ref{thm:M} and \ref{thm:B} in the literature, but our search was limited to arXiv, Hexagon and a few web searches.

\end{document}